\documentclass[11pt]{article}
\usepackage[a4paper,hmargin=2.4cm,vmargin=2.2cm]{geometry}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{enumitem}
\setlist{itemsep=1pt,parsep=1pt,topsep=3pt}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\allowdisplaybreaks
\title{Coefficientwise powers of real-rooted polynomials: exponents that work in every degree}
\author{Sebastian Senge\\Independent Researcher}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For a polynomial $f=\sum a_jX^j$ with positive coefficients and only real zeros let $T_pf=\sum a_j^pX^j$. We study the set $E$ of real $p>0$ for which $T_pf$ has only real zeros for every such $f$ of every degree.
\begin{itemize}
\item There is an absolute constant $p_0$ such that every real $p\ge p_0$ belongs to $E$.
\item The set $E$ is closed and closed under addition, and $p\in E$ is equivalent to the property for the polynomials $\sum_j\binom nja_j^pX^j$.
\item Every integer $q\ge3$ is an interior point of $E$.
\item For every $p>2$, membership in $E$ follows from the absence of a multiple zero at $-1$ in a compact family of series, which depends only on a lower bound for $p-2$.
\item In degree $n\le8$ every real $p\ge2$ works, and in degrees $9$, $10$ and $11$ so does every $p\ge2.2441$, $p\ge2.5076$ and $p\ge2.7362$.
\end{itemize}
To our knowledge the statements on large exponents, on the integers, on the compact family and on the degrees 7 to 11 are new; sharp exponents for degrees 4, 5 and 6 were known. The constant $p_0$ is effective but is not computed to a useful value, and the radii of the neighbourhoods of the integers come from a compactness argument. The degree bounds use exact computer algebra and interval arithmetic.
\end{abstract}

\section{Results}

Let $C_n$ be the set of polynomials $f=\sum_{j=0}^na_jX^j$ of exact degree $n$ with all $a_j>0$ and only real, hence negative, zeros. For real $p$ let $T_pf=\sum_ja_j^pX^j$, and let $E$ be the set of real $p>0$ such that $T_pf$ has only real zeros for every $f\in C_n$ and every $n$. The question which exponents work, up to a prescribed degree or in all degrees, is asked in \cite[Question 38.4]{khare}. Positive integers belong to $E$ by a classical theorem on coefficientwise products. In \cite{wz} it was shown that for each fixed degree all sufficiently large $p$ work, with a bound that depends on the degree. The sharp exponent for quartics is given in \cite{quartic}, for quintics every $p\ge7/5$ works \cite{kim}, and the sharp exponents for degrees five and six are given in \cite{quintic}. In \cite[Theorem 1.1]{km} it was shown that for $f=(1+X)^n$ the polynomial $T_pf$ has only real zeros in every degree exactly when $p=1$ or $p\ge2$. So no exponent $p<2$ with $p\ne1$ belongs to $E$.

\begin{theorem}\label{T1}
There is an absolute constant $p_0$ such that for every real $p\ge p_0$, every $n$ and every $f\in C_n$ the polynomial $T_pf$ has $n$ distinct real zeros. In particular $[p_0,\infty)\subset E$.
\end{theorem}

\begin{proposition}\label{P2}
The set $E$ is closed in $(0,\infty)$ and closed under addition, and it contains $1,2,3,\dots$. In particular $[2,\infty)\subset E$ if and only if $[2,3]\subset E$.
\end{proposition}

\begin{proposition}\label{P3}
Let $q>0$. The statement that $\sum_j\binom nja_j^qX^j$ has only real zeros for every $n$ and every $f\in C_n$ holds if and only if $q\in E$.
\end{proposition}

For $n\le6$ the first case of the following theorem is contained in the results cited above, and the proof given here covers it as well.

\begin{theorem}\label{T4}
Let $f\in C_n$. Then $T_pf$ has $n$ distinct real zeros if $n\le8$ and $p\ge2$, if $n=9$ and $p\ge2.2441$, if $n=10$ and $p\ge2.5076$, or if $n=11$ and $p\ge2.7362$.
\end{theorem}

\begin{theorem}\label{T5}
Let $q\ge3$ be real with $q-1\in E$; this covers every integer $q\ge3$. Then there is $\delta(q)>0$ such that $[q-\delta(q),q+\delta(q)]\subset E$, and for these exponents the zeros of $T_pf$ are distinct in every degree. Consequently $[2,\infty)\subset E$ if and only if $E$ contains all $p$ with $2<p<3-\delta(3)$.
\end{theorem}

For $V>0$ let $\mathcal G_V$ be the set of functions $g(X)=e^{\alpha X}\prod_i(1+t_iX)$ with $\alpha\ge0$, $0<t_i\le1$ (finitely or countably many) and $\alpha+\sum t_i\le4V$, and let
\[Q_V=\Bigl\{\Phi(X)=g(X)h(1/X)=\sum_{k\in\mathbb Z}b_kX^k:\ g,h\in\mathcal G_V\Bigr\}.\]
The family $Q_V$ is compact for locally uniform convergence on $\mathbb C\setminus\{0\}$.

\begin{theorem}\label{T6}
For every $\varepsilon>0$ there is $V=V(\varepsilon)$ with the following property. Let $p\ge2+\varepsilon$, and suppose that for no $\Phi=\sum b_kX^k\in Q_V$ the series $\sum b_k^pX^k$ has a multiple zero at $X=-1$. Then $T_pf$ has only simple real zeros for every $f\in C_n$ and every $n$, so that $p\in E$.
\end{theorem}

Together with the cited result on $(1+X)^n$, Proposition \ref{P2} and Theorems \ref{T1} and \ref{T5} give
\[\{1,2\}\cup\bigcup_{q=3}^\infty[q-\delta(q),q+\delta(q)]\cup[p_0,\infty)\ \subset\ E\ \subset\ \{1\}\cup[2,\infty).\]

\section{The elementary statements}

We use the following classical facts. Newton's inequalities give, for $f\in C_n$ and $1\le j\le n-1$,
\begin{equation}\label{newton}
a_{j-1}a_{j+1}\le\frac{j(n-j)}{(j+1)(n-j+1)}\,a_j^2.
\end{equation}
By the theorem of Malo and Schur \cite{rs}, if $\sum a_jX^j$ and $\sum b_jX^j$ have only real zeros and one of them has nonnegative coefficients and zeros of one sign, then $\sum a_jb_jX^j$ has only real zeros. We also use the theorems of Hurwitz and Rouch\'e, Cauchy's estimates, Chebyshev's inequality and the Cauchy-Binet formula.

\begin{proof}[Proof of Proposition \ref{P2}]
The set is closed by Hurwitz's theorem. If $p,p'\in E$, then $a_j^{p+p'}=a_j^pa_j^{p'}$ and the theorem of Malo and Schur applies. Clearly $1\in E$. If $[2,3]\subset E$, then adding $1$ repeatedly gives $[2,\infty)\subset E$.
\end{proof}

\begin{proof}[Proof of Proposition \ref{P3}]
If $q\in E$, apply the theorem of Malo and Schur to $T_qf$ and $(1+X)^n$. Conversely assume the statement for $q$ and let $f\in C_d$. For $M\ge1$ and $\epsilon>0$ let $F=f(X)(X+\epsilon)^M(1+\epsilon X)^M\in C_n$, where $n=2M+d$. As $\epsilon\to0$ the coefficients of $F$ tend to those of $X^Mf$. By the statement for $F$ and Hurwitz's theorem, $\sum_{i\le d}\binom{2M+d}{M+i}a_i^qX^i$ has only real zeros. Divide by $\binom{2M+d}{M}$. For fixed $i$ we have $\binom{2M+d}{M+i}/\binom{2M+d}M\to1$ as $M\to\infty$. By Hurwitz's theorem $T_qf$ has only real zeros.
\end{proof}

\begin{lemma}[Sign test]\label{sign}
Let $f\in C_n$, $p>0$, $1\le j\le n-1$, $N_j=a_{j-1}a_{j+1}/a_j^2$ and $\rho_j=(a_{j-1}/a_{j+1})^{1/2}$. If $N_j^p<1/4$, then $(-1)^jT_pf(-\rho_j^p)>0$.
\end{lemma}
\begin{proof}
The numbers $a_k^p\rho_j^{pk}$, divided by the one at $k=j$, are $1$ at $j$ and $u=N_j^{p/2}<1/2$ at $j-1$ and $j+1$. By strict log-concavity they decrease strictly on both sides of $j$. So the alternating sum on each side of $j$ lies in $[-u,0]$, and the total has sign $(-1)^j$ since $1-2u>0$.
\end{proof}

We have $\rho_1<\rho_2<\dots<\rho_{n-1}$ by strict log-concavity. The polynomial $T_pf$ is positive at $0$ and has sign $(-1)^n$ near $-\infty$. So in order to get $n$ distinct real zeros it is enough to find points
\begin{equation}\label{S}
0<x_1<\dots<x_{n-1}\quad\text{with}\quad(-1)^jT_pf(-x_j^p)>0.
\end{equation}

\section{Degrees up to eleven}

This section proves Theorem \ref{T4}. The case $n=1$ is trivial. For $n=2$ the discriminant of $T_pf$ is $a_1^{2p}-4(a_0a_2)^p>0$, because $a_1^2\ge4a_0a_2$ and $p>1$. Let $3\le n\le11$.

\subsection{Quantities}
For $1\le k\le n-1$ let $t_k=(a_{k-1}/a_{k+1})^{1/2}$ and $c_i=c_i^{(k)}=a_{k+i}t_k^i/a_k$, with $c_i=0$ if $k+i$ lies outside $\{0,\dots,n\}$. Define
\[S_k(f,p)=\sum_i(-1)^ic_i^p=\frac{(-1)^kT_pf(-t_k^p)}{a_k^pt_k^{kp}}.\]
Let $x_j=a_{j-1}a_{j+1}/a_j^2$ for $1\le j\le n-1$ and $x_j=0$ otherwise. By \eqref{newton}, $x_j\le X_j:=\frac{j(n-j)}{(j+1)(n-j+1)}<1$. Let $X=\max_jX_j$. Then $c_0=1$, $c_1=c_{-1}=x_k^{1/2}$, and for $i\ge1$
\begin{equation}\label{ratio}
c_{\pm(i+1)}/c_{\pm i}=x_k^{1/2}x_{k\pm1}\cdots x_{k\pm i}<1.
\end{equation}
It is enough to show that $S_k(f,p)>0$ for all $1\le k\le n-1$. Indeed $t_1<t_2<\dots<t_{n-1}$, the polynomial $T_pf$ is positive at $0$, has sign $(-1)^k$ at $-t_k^p$ and sign $(-1)^n$ near $-\infty$, which gives $n$ sign changes.

\subsection{The flow \texorpdfstring{$f(X+e)$}{f(X+e)}}
Let $f_e(X)=f(X+e)$ for $e\ge0$. It has positive coefficients and only real zeros. The number $S_k$ is unchanged when $f$ is replaced by $Cf(sX)$ with $C,s>0$. As $e\to\infty$ we have $f_e(eX)/f_e(0)=\prod_i\frac{X+(r_i+e)/e}{(r_i+e)/e}\to(1+X)^n$, where the $-r_i$ are the zeros of $f$. So $S_k(f_e,p)\to S_k((1+X)^n,p)$. Hence, if $S_k(f_e,p)$ is nonincreasing in $e$, then
\begin{equation}\label{extremal}
S_k(f,p)\ge S_k((1+X)^n,p).
\end{equation}
Now $da_j/de=(j+1)a_{j+1}=\lambda_ja_j$ with $\lambda_j=(j+1)a_{j+1}/a_j$ and $\lambda_n=0$. Hence $d(\log c_i)/de=\mu_i$ with
\begin{gather*}
\mu_i=\lambda_{k+i}-\lambda_k+\tfrac i2(\lambda_{k-1}-\lambda_{k+1}),\qquad\mu_0=0,\qquad\mu_1=\mu_{-1}=\tfrac12\delta_k,\\
\delta_j=\lambda_{j-1}+\lambda_{j+1}-2\lambda_j\quad(1\le j\le n-1),
\end{gather*}
and with $\delta_j=0$ for other $j$. Moreover
\begin{equation}\label{deriv}
\frac{dS_k}{de}=p\sum_i(-1)^ic_i^p\mu_i.
\end{equation}
The second difference of $\mu$ at $i$ is $\delta_{k+i}$. So for $i\ge1$ (and mirrored, with $\delta_{k-l}$, for $-i$)
\begin{equation}\label{mu}
\mu_i=\frac i2\delta_k+\sum_{l=1}^{i-1}(i-l)\delta_{k+l}.
\end{equation}

\begin{lemma}\label{delta}
We have $\delta_j\ge0$.
\end{lemma}
\begin{proof}
Let $g=f^{(j-1)}$, of degree $n-j+1\ge2$, with zeros $-s_i$, and let $P_m=\sum_is_i^{-m}$. At $0$ we have $g'/g=P_1=\lambda_{j-1}$, then $u:=g''/g'=P_1-P_2/P_1=\lambda_j>0$, and $g'''/g''=u+u'/u=\lambda_{j+1}$. With $\psi=g'/g$ we have $u=\psi+\psi'/\psi$, so $\delta_j=u'/u-\psi'/\psi=(\log(u/\psi))'$. Further $u/\psi=1+\psi'/\psi^2$ has derivative
\[\frac{\psi\psi''-2\psi'^2}{\psi^3}=\frac{2(P_1P_3-P_2^2)}{P_1^3}\ge0\]
by the Cauchy-Schwarz inequality, since $\psi'=-P_2$ and $\psi''=2P_3$ at $0$.
\end{proof}
So all $\mu_i\ge0$.

\subsection{Two families of polynomial inequalities}
We need the following inequalities, with constants $\alpha,K$ depending on $n$:
\begin{align*}
\text{(Q)}\quad&x_jx_{j\pm1}^2(\delta_j+\delta_{j\pm1})\le\alpha\,\delta_j,\\
\text{(A)}\quad&x_kx_{k+1}^2(\delta_k+\delta_{k+1})+x_kx_{k-1}^2(\delta_k+\delta_{k-1})\le K\delta_k\qquad(n/2\le k\le n-1).
\end{align*}
In (Q) the sign minus is used for $2\le j\le n-1$ and the sign plus for $n/2\le j\le n-2$.
\begin{center}
\begin{tabular}{lrrrr}
$n$ & $\alpha$ & $K$ & $X$ & $2X^5+\alpha X^2$\\\hline
$3$ to $8$ & $1$ & $1$ & $\le16/25$ & $\le0.625$\\
$9$ & $1$ & $1.16$ & $2/3$ & $0.708$\\
$10$ & $1$ & $1.32$ & $25/36$ & $0.806$\\
$11$ & $6/5$ & $1.45$ & $5/7$ & $0.985$
\end{tabular}
\end{center}
\begin{lemma}\label{cert}
With the constants of the table, (Q) and (A) hold for every $f\in C_n$.
\end{lemma}
\begin{proof}
This is a computation in exact integer arithmetic. Everything in (Q) and (A) at index $j$ involves only $a_{j-2},a_{j-1},\dots$. Let $l=j-2\ge0$, with $j=k$ in (A). The polynomial $f^{(l)}$ has degree $m=n-l$ and only negative zeros $-1/z_i$ with $z_i>0$, so
\[a_{l+i}=\mathrm{const}\cdot\binom n{l+i}e_i(z)\Big/\binom mi,\]
where $e_i$ is the elementary symmetric polynomial. Multiply each inequality by its positive denominators; here $\delta_ja_{j-1}a_ja_{j+1}$ is a polynomial in the $a$'s. By symmetry in $z$ we may order $z_1\le z_2\le\cdots$. Substitute $z_1=t_0$, $z_2=t_0+t_1,\dots$ with $t_i\ge0$. In every case the resulting polynomial (right side minus left side) has only nonnegative integer coefficients. The program \texttt{sim/cert.py} expands these polynomials and checks the signs of their coefficients.
\end{proof}

\subsection{Monotonicity}
Let $k\ge n/2$, let $T_i^\pm(p)=c_{\pm i}^p\mu_{\pm i}\ge0$ and $T_i=T_i^++T_i^-$.

\paragraph{Claim (B).} $T_{i+1}^\pm(p)\le T_i^\pm(p)$ for $i\ge2$ and $p\ge2$. By \eqref{ratio} it suffices to take $p=2$. Let $c_{i+1}$ be nonzero, that is $k+i+1\le n$ (otherwise there is nothing to show), and let
\[D=(c_{i+1}/c_i)^2=x_kx_{k+1}^2\cdots x_{k+i}^2\le X^5.\]
By \eqref{mu}, $\mu_{i+1}=\frac{i+1}2\delta_k+\sum_{l=1}^i(i+1-l)\delta_{k+l}$. Inequality (Q) with the sign plus at $j=k+i-1$ gives $D\delta_{k+i}\le\alpha X^2\delta_{k+i-1}$, because the factors of $D$ that are left over are $x_k\bigl(\prod_{l=1}^{i-2}x_{k+l}^2\bigr)x_{k+i-1}\le X^2$. Compare with $\mu_i$ in \eqref{mu}: in $D\mu_{i+1}$ the coefficient of $\delta_{k+l}$ for $0\le l\le i-2$ is at most $\frac32D\le\frac32X^5$ times the one in $\mu_i$, and that of $\delta_{k+i-1}$ is at most $2D+\alpha X^2\le2X^5+\alpha X^2\le1$. The minus side is the same, with the minus case of (Q).

\paragraph{Claim (C).} $T_2(p)\le T_1(p)$ for $p\ge2$ if $K=1$, and in general for $p\ge p_*:=2+\frac{2\ln K}{3\ln(1/X)}$. By \eqref{ratio}, $(c_{\pm2}/c_1)^2=x_kx_{k\pm1}^2\le X^3$. By \eqref{mu}, $T_1(2)=c_1^2\delta_k$ and $\mu_{\pm2}=\delta_k+\delta_{k\pm1}$. So (A) says that $T_2(2)\le KT_1(2)$, and
\[T_2(p)\le(c_1X^{3/2})^{p-2}\,T_2(2)\le X^{3(p-2)/2}KT_1(p)\le T_1(p).\]

By \eqref{deriv}, $dS_k/de=p\bigl(-T_1+T_2-(T_3-T_4)-(T_5-T_6)-\cdots\bigr)\le0$. So \eqref{extremal} holds for $k\ge n/2$. For $k<n/2$ apply \eqref{extremal} to the reversed polynomial $X^nf(1/X)$, whose $S_{n-k}$ equals $S_k(f)$. So \eqref{extremal} holds for all $k$. The values of $p_*$, rounded up, are $2.24404$ for $n=9$, $2.50759$ for $n=10$ and $2.73620$ for $n=11$, and $p_*=2$ for $n\le8$.

\subsection{The binomial}
\begin{lemma}\label{base}
We have $S_k((1+X)^n,p)>0$ for all $1\le k\le n-1$, all $p\ge2$ and $2\le n\le11$.
\end{lemma}
\begin{proof}
By symmetry it suffices to take $k\le n/2$. For $p\in[2,12]$ the program \texttt{sim/base.py} covers the interval by boxes on which ball arithmetic gives a positive enclosure. For $p\ge12$ we have $S_k\ge1-\sum_{i\text{ odd}}c_i^p$; the right side increases with $p$ and is positive at $12$.
\end{proof}

With \eqref{extremal} and Lemma \ref{base} we get $S_k(f,p)>0$ in the ranges of Theorem \ref{T4}, which proves it. The inequality \eqref{extremal} is an extremal property of $(1+X)^n$ among all $f\in C_n$ in these ranges.

\section{Large exponents}

This section proves Theorem \ref{T1}. In it $C$ denotes absolute constants, which may change from line to line.

\subsection{Set-up and small variance}
Write $f=c\prod_i(1+r_iX)$. For $\rho>0$ put $p_i=\rho r_i/(1+\rho r_i)$, $q_i=1-p_i$ and $\varpi_k=a_k\rho^k/f(\rho)$. Then $(\varpi_k)$ is the law of a sum $Z$ of independent Bernoulli variables with parameters $p_i$, and $\mu=\sum p_i$ and $v=\sum p_iq_i$ are its mean and variance. Let $\varphi(u)=\mathbb Ee^{iuZ}$. Then $|\varphi(u)|^2=\prod\bigl(1-4p_iq_i\sin^2(u/2)\bigr)$, so
\begin{equation}\label{phi}
|\varphi(u)|\le\exp\bigl(-2v\sin^2(u/2)\bigr)\le\exp(-2vu^2/\pi^2)\qquad(|u|\le\pi).
\end{equation}
Also $d\mu/d\log\rho=v$ and
\begin{equation}\label{dv}
\Bigl|\frac{d\log v}{d\log\rho}\Bigr|=\frac{\bigl|\sum p_iq_i(1-2p_i)\bigr|}{v}\le1.
\end{equation}
For the choice $\rho=\rho_j$ of Lemma \ref{sign} write $v_j$ for $v$; then $\varpi_{j-1}=\varpi_{j+1}$, and $\varpi_j$ is the largest of the $\varpi_k$.

\begin{lemma}\label{smallvar}
For every $M>0$ there is $c(M)>0$ such that $N_j\le1-c(M)$ whenever $v_j\le M$, for all $n$, $f$ and $j$.
\end{lemma}
\begin{proof}
Let $m$ be the number of $i$ with $p_i>1/2$. Then $Z=m+X-Y$, where $X$ and $Y$ are independent sums of Bernoulli variables with parameters $p_i$ (for $p_i\le1/2$) and $q_i$ (for $p_i>1/2$) respectively. So $\mathbb EX+\mathbb EY\le2v\le2M$. Let $(x_k)$ and $(y_l)$ be their laws. Then $\varpi_{j+b-a}=\sum_kx_{k-a}y_{k-b+m-j}$ for $a,b\in\{0,1\}$. By the Cauchy-Binet formula $D=\varpi_j^2-\varpi_{j-1}\varpi_{j+1}$ is a sum of products of a $2\times2$ minor of $(x_{k-a})$ and one of $(y_{k-b+m-j})$; all of these are nonnegative by log-concavity. Keep only adjacent columns, and use Newton's inequalities for $X$ and $Y$ in the form $x_k^2-x_{k-1}x_{k+1}\ge x_k^2/(k+1)$. With $l=k+m-j$ this gives
\[D\ge\sum_k\frac{x_k^2y_l^2}{(k+1)(l+1)}.\]
By Chebyshev's inequality $\mathbb P(|Z-\mu|\le\sqrt{2v})\ge1/2$, so $\varpi_j=\max_k\varpi_k\ge\gamma:=1/\bigl(2(2\sqrt{2M}+1)\bigr)$. Take an integer $R\ge4M/\gamma$. By Markov's inequality $\mathbb P(X>R\text{ or }Y>R)\le2M/R\le\varpi_j/2$. So, the sums running over $k$ with $l=k+m-j$ and $k,l\le R$,
\[\frac{\varpi_j}2\le\sum x_ky_l\le D^{1/2}\Bigl(\sum(k+1)(l+1)\Bigr)^{1/2}\le D^{1/2}(R+1)^{3/2}.\]
Hence $1-N_j=D/\varpi_j^2\ge1/\bigl(4(R+1)^3\bigr)$.
\end{proof}

\subsection{An analytic interpolation of \texorpdfstring{$\log\varpi_k$}{log pi k}}
Let $K(z)=\log\mathbb Ee^{zZ}=\sum_i\log(q_i+p_ie^z)$, analytic in $|\Im z|<\pi$. Note that $K'(0)=\mu$ and $K''(0)=v$.

\begin{lemma}\label{cum}
For complex $t$ we have $|K''(t)|\le6v$ if $|t|\le1$; $|K'''(t)|\le12v$ and $|K''''(t)|\le48v$ if $|t|\le1/2$; and $|K''(t)-v|\le v/10$ if $|t|\le r_0:=1/120$.
\end{lemma}
\begin{proof}
With $e^c=p_i/q_i$ the $i$-th term of $K''$ is $1/\bigl(4\cosh^2((c+t)/2)\bigr)$, and $|\cosh((x+iy)/2)|^2=(\cosh x+\cos y)/2$. As $\cos(\Im t)>0$ and $\cosh(c+\Re t)\ge e^{-|\Re t|}\cosh c$, the modulus of this term is at most $p_iq_i(1+\cosh c)e^{|\Re t|}/\cosh c\le2e\,p_iq_i$. The rest follows from Cauchy's estimates on discs of radius $1/2$ and by integration.
\end{proof}

So $K'$ is injective on $|t|<r_0$, and for $r\le r_0$ it maps $|t|<r$ onto a set containing the disc $|z-\mu|<0.9\,rv$. For $z=K'(t)$ the number $|z-\mu|$ lies between $0.9\,v|t|$ and $1.1\,v|t|$. Define the entire function
\[a(z)=\frac1{2\pi}\int_{-\pi}^\pi\varphi(u)e^{-iuz}\,du.\]
For integers $k$ we have $a(k)=\varpi_k$ (zero outside $\{0,\dots,n\}$), and $a$ is real on the real axis.

\begin{lemma}\label{saddle}
There are absolute constants $r_1,M_1>0$ such that for $v\ge M_1$, $|t|<r_1$ and $z=K'(t)$
\[a(z)=e^{K(t)-zt}\bigl(2\pi K''(t)\bigr)^{-1/2}(1+\epsilon),\qquad|\epsilon|\le C/v\le1/2.\]
\end{lemma}
\begin{proof}
We have $a(z)=\frac1{2\pi i}\int_{-i\pi}^{i\pi}e^{K(s)-zs}\,ds$, and $e^{K(s)}$ is entire. Let $b=r_0/2$ and use the polygon with vertices $-i\pi$, $-ib$, $t-ib$, $t+ib$, $ib$, $i\pi$. Choose $r_1\le b/25$ with $1.1\pi r_1+0.55r_1^2\le b^2/\pi^2$.

On the outer parts $s=iu$, $b\le|u|\le\pi$, the integrand is by \eqref{phi} at most $\exp(-2vu^2/\pi^2+\pi|\Im z|)$, where $|\Im z|\le1.1\,v|t|$. Since $K(t)-tK'(t)=-t^2\int_0^1xK''(xt)\,dx$ has modulus at most $0.55\,v|t|^2$, the quotient of the integrand by $|e^{K(t)-zt}|$ is at most $\exp(-vb^2/\pi^2)$.

On the inner parts put $s=t+w$. Since $K'(t)=z$,
\[K(t+w)-z(t+w)-(K(t)-zt)=w^2\int_0^1(1-x)K''(t+xw)\,dx,\]
whose real part is at most $\frac v2\bigl(\Re w^2+|w|^2/10\bigr)$. On the two connecting segments $w=\pm ib-tx$ with $0\le x\le1$, so $\Re w^2\le-0.9b^2$ and $|w|^2\le1.1b^2$, and the quotient is at most $\exp(-0.39\,vb^2)$. On $w=iu$, $|u|\le b$, the real part is at most $-0.45vu^2$, and the exponent is $-K''(t)u^2/2+W$ with $W=-iK'''(t)u^3/6+O(vu^4)$. As $|e^W-1-W|\le\frac{|W|^2}2\max(1,e^{\Re W})$, the integral over this part is
\[\int e^{-K''(t)u^2/2}(1+W)\,du+O\Bigl(\int v^2u^6e^{-0.45vu^2}\,du\Bigr).\]
The cubic term is odd and drops out, and what remains is $(2\pi/K''(t))^{1/2}\bigl(1+O(1/v)\bigr)$.
\end{proof}

So $a$ has no zeros on $\{K'(t):|t|<r_1\}$, and $\ell(z):=\log a(z)$, real on the real axis, is analytic there.

\begin{lemma}\label{ell}
There are absolute constants $r>0$ and $M_2$ such that for $v\ge M_2$ on the disc $|z-\mu|\le rv$
\[\Bigl|\ell''(z)+\frac1v\Bigr|\le\min\Bigl(C\,\frac{|z-\mu|+1}{v^2},\ \frac1{20v}\Bigr),\qquad|\ell'''(z)|\le\frac C{v^2},\]
and $|\ell'(\mu)|\le C/v$.
\end{lemma}
\begin{proof}
We have $\ell=[K(t)-zt]+[-\frac12\log(2\pi K''(t))+\log(1+\epsilon)]$. The first bracket has the derivatives $-t$, $-1/K''(t)$ and $K'''(t)/K''(t)^3$ in $z$. The second is a constant plus an analytic function bounded by $C$, so by Cauchy's estimates on discs of radius $cv$ its first, second and third derivatives are $O(1/v)$, $O(1/v^2)$ and $O(1/v^3)$. Finally $|1/K''(t)-1/v|\le C|t|/v$ and $|t|\le|z-\mu|/(0.9v)$. Now decrease $r$.
\end{proof}
Since $v\le\min(\mu,n-\mu)$ and $r<1$, the real interval $|x-\mu|\le rv$ lies in $[0,n]$.

Take $\rho=\rho_j$ with $v=v_j\ge M_2$, where $M_2$ is enlarged if necessary. The function $\ell$ is strictly concave on this interval, with its maximum within $C$ of $\mu$, so by log-concavity the sequence $(\varpi_k)$ is strictly monotone on either side of $\mu$ at distance larger than $C$. As $\varpi_{j-1}=\varpi_{j+1}$, this gives $|j-\mu|\le C$. From $\ell(j+1)=\ell(j-1)$ we get
\begin{equation}\label{lj}
|\ell'(j)|\le C/v^2.
\end{equation}
Moreover
\begin{equation}\label{Nj}
\log N_j=\ell(j+1)+\ell(j-1)-2\ell(j)\le-0.95/v_j,
\end{equation}
and, if $j+1\le n-1$,
\begin{equation}\label{gap}
\log\frac{\rho_{j+1}}{\rho_j}=-\frac12\bigl[\ell(j+2)-\ell(j+1)-\ell(j)+\ell(j-1)\bigr]=\frac{1+O(1/v_j)}{v_j},
\end{equation}
since $\rho_{j+1}^2/\rho_j^2=a_ja_{j+1}/(a_{j+2}a_{j-1})$ and the powers of $\rho$ cancel. The same holds with $v_{j+1}$ in place of $v_j$ if $v_{j+1}\ge M_2$.

\begin{corollary}\label{regimeA}
If $p\ge p_0$ with $p_0$ large and $v_j\le p/4$, then $N_j^p<1/4$.
\end{corollary}
\begin{proof}
If $v_j\ge M_2$, then $N_j^p\le e^{-3.8}$ by \eqref{Nj}. If $v_j<M_2$, use Lemma \ref{smallvar} and $p_0>\log4/\bigl(-\log(1-c(M_2))\bigr)$.
\end{proof}

\subsection{Large variance}
Fix $r$, $M_2$ and the constants $C$, $C_3$ below first. Then take $p_0\ge8M_2$ so large that $40\theta\le r/2$, where $\theta=\pi/p$ and $p\ge p_0$, and that every quantity $C\theta$ below is as small as required. Let $p\ge p_0$ and let $j$ be an index with $v:=v_j\ge p/8$; let $\rho=\rho_j$, let $\ell$ be as above, and let $h=v/p\ge1/8$. For real $\lambda$ with $|\lambda|\le3\theta$ put
\[S(\lambda)=\sum_k(-1)^k\bigl(\varpi_ke^{\lambda k}\bigr)^p,\]
which is a positive factor times $T_pf(-(\rho e^\lambda)^p)$. Here $1/v\le8/p\le3\theta$. All points used below, up to $x_0\pm(R+3)$, lie in $|z-j|\le40\theta v$, where by Lemma \ref{ell} and $|j-\mu|\le C$
\begin{equation}\label{six}
\Bigl|\ell''+\frac1v\Bigr|\le\frac{C\theta}v,\qquad|\ell'''|\le\frac C{v^2}.
\end{equation}

\paragraph{The saddle point.} The map $z\mapsto z+v(\ell'(z)+\lambda+i\theta)$ is a contraction of the disc $|z-j|\le5\theta v$ into itself, by \eqref{lj} and \eqref{six}. So there is exactly one $z_*=z_*(\lambda)=x_0+iH$ in this disc with $\ell'(z_*)=-\lambda-i\theta$, and it is smooth in $\lambda$. From $\Im\ell'(z_*)=\int_0^H\Re\ell''(x_0+iy)\,dy$ we get $H=\theta v(1+O(\theta))$. Put $L(z)=\ell(z)+\lambda z$. From $\Re L'(z_*)=0$ and $|\Im\ell''(x_0+iy)|\le Cy/v^2$ we get
\begin{equation}\label{seven}
|L'(x_0)|\le CH^2/v^2\le C\theta^2.
\end{equation}
Define $\Psi(\lambda)=\frac1\pi\Im\bigl[pL(z_*)+i\pi z_*\bigr]$. As $pL+i\pi z$ is stationary at $z_*$,
\begin{equation}\label{eight}
\Psi'(\lambda)=pH/\pi=v\,(1+O(\theta))>0.
\end{equation}

\begin{lemma}\label{sum}
We have $S(\lambda)=B\bigl[\cos(\pi\Psi(\lambda))+e\bigr]$ with $B>0$ and $|e|<1/2$.
\end{lemma}
\begin{proof}
Let $R=10\theta v=10\pi h\ge3.9$, let $c_-,c_+$ be half-integers with $x_0-c_-$ and $c_+-x_0$ in $[R,R+1)$, and integrate $e^{pL(z)}/(2i\sin\pi z)$ over the boundary of $[c_-,c_+]\times[-H,H]$. The residue theorem gives $\sum_{c_-<k<c_+}(-1)^ke^{pL(k)}$. On $\Im z=H$ we have $1/\sin\pi z=-2ie^{i\pi z}/(1-e^{2\pi iz})$. By symmetry the horizontal sides give $2\Re I$, where
\[I=\int_{c_-}^{c_+}\frac{e^{pL(x+iH)+i\pi(x+iH)}}{1-e^{2\pi i(x+iH)}}\,dx.\]

(a) Put $\Gamma=|e^{pL(z_*)+i\pi z_*}|$. Along the line, with $t=x-x_0$, the exponent is its value at $z_*$ plus $-\frac{pt^2}{2v}(1+O(\theta))$, by \eqref{six}. So without the last factor the integral is
\[e^{pL(z_*)+i\pi z_*}(2\pi h)^{1/2}\bigl(1+O(\theta)+O(e^{-40})\bigr);\]
the truncation costs $e^{-R^2/(2h)}\le e^{-50\pi^2h}$. The last factor is $1+O$ with $|O|\le e^{-2\pi H}/(1-e^{-2\pi H})\le0.11$, since $2\pi H\ge0.95\cdot2\pi^2h\ge2.34$.

(b) The size of $\Gamma$: we have $\Re L(z_*)=L(x_0)-\int_0^H(H-y)\Re\ell''(x_0+iy)\,dy$, so
\[\log\Gamma\ge pL(x_0)+\frac{pH^2}{2v}(1-C\theta)-\pi H=pL(x_0)-(1+O(\theta))\frac{\pi^2h}2.\]

(c) The vertical sides: at $c_++iy$ (and likewise at $c_-$), using \eqref{seven}, $p|L'(x_0)|(R+1)\le C\theta h$ and \eqref{six},
\[p\Re L\le pL(x_0)+C\theta h-(1-C\theta)\frac{pR^2}{2v}+(1+C\theta)\frac{pH^2}{2v}\le pL(x_0)-49\pi^2h,\]
because $pR^2/(2v)=50\pi^2h$ and $pH^2/(2v)=(1+O(\theta))\pi^2h/2$ (the loss $O(\theta)h$ is covered by the remaining $0.5\pi^2h$). Also $|\sin\pi z|\ge1$ there. Both sides together contribute at most $2He^{pL(x_0)-49\pi^2h}$.

(d) The terms with $k>c_+$ (and likewise those with $k<c_-$): the first is at most $e^{pL(x_0)-49\pi^2h}$, and there $pL'\le C\theta-0.9\cdot10\pi<-28$, so the first ratio is below $e^{-28}$; by log-concavity of $(\varpi_ke^{\lambda k})$ all later ratios are smaller. The sum is at most $1.1$ times the first term.

By (b), (c) and (d) the contributions in (c) and (d) together are at most
\[(2H+3)\,e^{-48\pi^2h}\,\Gamma\le10^{-20}(2\pi h)^{1/2}\,\Gamma\qquad(h\ge1/8).\]
With $B=2(2\pi h)^{1/2}\Gamma$ and $p_0$ large the lemma follows.
\end{proof}

\begin{lemma}\label{root}
We have $|\Psi(0)-j|\le C\theta^2v$. So there is a unique $\lambda_j$ with $|\lambda_j|\le C_3\theta^2\le\theta/4$ and $\Psi(\lambda_j)=j$, and $S(\lambda_j)$ has sign $(-1)^j$.
\end{lemma}
\begin{proof}
Let $\lambda=0$. By \eqref{lj}, \eqref{seven} and \eqref{six}, $|x_0-j|\le Cv(\theta^2+1/v^2)\le C\theta^2v$. Next
\[\Im\ell(z_*)=H\ell'(x_0)-\int_0^H(H-y)\Im\ell''(x_0+iy)\,dy,\]
so $|\Im\ell(z_*)|\le C\theta^2H+CH^3/v^2\le C\theta^3v$. As $\Psi(0)=x_0+\frac p\pi\Im\ell(z_*)$ and $p/\pi=1/\theta$, the first claim follows. Then use \eqref{eight} and Lemma \ref{sum}.
\end{proof}

\subsection{The order of the points}
Let $x_j=\rho_j$ if $v_j\le p/4$ (type A) and $x_j=\rho_je^{\lambda_j}$ if $v_j>p/4$ (type B). The signs required in \eqref{S} follow from Corollary \ref{regimeA} with Lemma \ref{sign}, and from Lemma \ref{root}. It remains to show that $x_j<x_{j+1}$; then \eqref{S} proves Theorem \ref{T1}.

\paragraph{Both of type A.} We have $\rho_j<\rho_{j+1}$.

\paragraph{One of each type.} Let $i$ be the index of type B. By \eqref{gap} and \eqref{dv} the numbers $v_j$ and $v_{j+1}$ differ by a factor $1+O(1/p)$, so $v_i\le p/3$, and $\log(\rho_{j+1}/\rho_j)\ge0.9/v_i\ge2.7/p$, while $|\lambda_i|\le C_3\pi^2/p^2$.

\paragraph{Both of type B.} Compare the interpolations $\ell_j,\ell_{j+1}$ for the radii $\rho=\rho_j<\rho'=\rho_{j+1}$; let $d=\log(\rho'/\rho)\le1.1/v_j$ and $v=v_j$. In the plane slit along the negative axis let
\[Q_\rho(z)=\frac1{2\pi i}\int_{|w|=\rho}f(w)w^{-z-1}\,dw,\]
with the argument running from $-\pi$ to $\pi$. Then the function $a$ for the radius $\rho_j$ is $a_j(z)=\rho^zQ_\rho(z)/f(\rho)$, and likewise for $j+1$. By Cauchy's theorem $Q_{\rho'}-Q_\rho$ is the sum of two integrals along the sides of the slit, so
\[|Q_{\rho'}(z)-Q_\rho(z)|\le\frac1\pi e^{\pi|\Im z|}\int_\rho^{\rho'}|f(-y)|\,y^{-\Re z-1}\,dy.\]
By \eqref{phi} at $u=\pi$ we have $|f(-y)|\le f(y)e^{-2v(y)}$, where $v(y)$ is the variance at radius $y$ and $v(y)\ge0.9v$. Also $f(y)y^{-x}\le Cf(\rho)\rho^{-x}$ for $|x-\mu|\le v$ and $y\in[\rho,\rho']$, since $\log(y/\rho)\le1.1/v$. For $|z-j|\le45\theta v$ with $\theta$ small, Lemma \ref{saddle} gives $|a_j(z)|\ge e^{-0.1v}$, and $\pi|\Im z|\le0.1v$. Hence $|Q_{\rho'}/Q_\rho-1|\le e^{-v}$, that is,
\[\ell_{j+1}(z)=\ell_j(z)+dz+\mathrm{const}+\omega(z),\qquad|\omega|\le2e^{-v}\quad(|z-j|\le45\theta v),\]
with a real constant. By Cauchy's estimates $|\omega'|,|\omega''|,|\omega'''|\le Ce^{-v}$ on $|z-j|\le40\theta v$, so \eqref{lj} and \eqref{six} hold for $\ell_j+s\omega$, $s\in[0,1]$. The saddle points for $j$ and for $j+1$ lie in this disc, where $\Re(\ell_j+s\omega)''<0$, so $(\ell_j+s\omega)'$ is injective there and the two points coincide with the saddle points at $s=0$ and $s=1$. The derivative in $s$ of the critical value of $p(\ell_j+s\omega+\lambda z)+i\pi z$ is $p\,\omega(z_{*,s})$, where $z_{*,s}$ is the critical point. So, if $|\lambda|\le3\theta$ and $|\lambda-d|\le3\theta$, and with $\Psi_j$ denoting the function $\Psi$ for the index $j$,
\[|\Psi_j(\lambda)-\Psi_{j+1}(\lambda-d)|\le\frac{2p}\pi e^{-v}\le\frac12,\]
as $v>p/4$ and $p_0$ is large. Take $\lambda=\lambda_{j+1}+d$; then $|\lambda|\le\theta/4+4.4/p\le3\theta$. So $\Psi_j(\lambda)\ge j+1-\frac12>j=\Psi_j(\lambda_j)$, and $\Psi_j$ is increasing on $|\lambda|\le3\theta$. Hence $\lambda>\lambda_j$, that is, $x_{j+1}=\rho_je^{\lambda_{j+1}+d}>x_j$. This completes the proof of Theorem \ref{T1}.\qed

\section{Asymptotics above two}

From here on, for $f\in C_n$ written as $f=C\prod(1+t_iX)$ with $t_i>0$ we put
\[K(s)=\log f(e^s),\quad Y=K',\quad v(\lambda)=K''(\lambda),\quad S(\lambda)=T_pf(-e^{p\lambda})=\sum_k(-1)^ka_k^pe^{p\lambda k},\quad\theta=\pi/p.\]
The number $v(\lambda)$ is the local variance at radius $e^\lambda$. In this section and the next one $c$, $C$ and $V$ denote positive constants that may depend on the fixed parameters of the statement in which they occur, such as $p_-$, $P$ and $D_0$, but not on $n$, $f$ or $\lambda$. The numbers $a_k^2$ are the coefficients of $T_2f$. They are interpolated by an analytic function, and $a_k^p$ is its power $p/2$.

\subsection{The polynomial \texorpdfstring{$T_2f$}{T2 f} on circles}
For one zero write $k(s)=\log(1+te^s)$, and for $\sigma=\Re s$ put $T=te^\sigma$, $w=k''(\sigma)=T/(1+T)^2$, $D(u)=|1+Te^{iu}|^2$ and $\beta=2T/(1+T^2)\ge2w$.

\begin{lemma}\label{kpp}
Let $g=k''$, $s=\xi+iu$ and $w_0=k''(0)$. Let $0<\theta_2<\pi/2$. For $|u|\le\theta_2$ we have $|\arg g(s)|\le|u|$ and $\Re g(\xi+iu)\ge\cos(\theta_2)\,k''(\xi)$; further $e^{-|\xi|}w_0\le k''(\xi)\le e^{|\xi|}w_0$; and for $|u|\le\pi-d$ all derivatives of $g$ are at most $C_d\,k''(\xi)$.
\end{lemma}
\begin{proof}
With $a=\xi+\log t$ we have $g=1/\bigl(2(1+\cosh(a+iu))\bigr)$, $|1+\cosh(a+iu)|=\cosh a+\cos u$ and
\[\Re g=\frac{1+\cosh a\cos u}{2(\cosh a+\cos u)^2}\ge\cos(\theta_2)\,\frac{1+\cosh a}{2(1+\cosh a)^2}.\]
For the argument, $g=(y+1/y)^{-2}$ with $y=e^{(a+iu)/2}$, and $|\arg(y+1/y)|\le|u|/2$. Next $(\log k'')'(\xi)=-\tanh(a/2)$. The bounds on the derivatives follow from Cauchy's estimates.
\end{proof}
Summing over the zeros we get the following. For $|\Im s|\le b<\pi/2$ we have $|\arg K''(s)|\le|\Im s|$ and $\Re K''(s)\ge\cos(b)\,v(\Re s)$; for $|\Im s|\le\pi-d$ we have $|K^{(j)}(s)|\le C_{d,j}\,v(\Re s)$ for $j\ge2$; and $e^{-|h|}v(\sigma)\le v(\sigma+h)\le e^{|h|}v(\sigma)$.

Let
\[F(s)=T_2f(e^{2s})=\sum_ka_k^2e^{2ks}=\frac1{2\pi}\int_{-\pi}^\pi f(e^{s+i\alpha})f(e^{s-i\alpha})\,d\alpha\qquad(s\in\mathbb C).\]

\begin{lemma}\label{circle}
If $|u|\le\pi/2$, $\alpha$ is real and $s=\sigma+iu$, then
\[|f(e^{s+i\alpha})f(e^{s-i\alpha})|\le|f(e^s)|^2\exp\bigl(-\tfrac12v(\sigma)\cos u\,(1-\cos\alpha)\bigr).\]
In particular $|F(s)|\le|f(e^s)|^2$ for $|\Im s|\le\pi/2$.
\end{lemma}
\begin{proof}
For one zero,
\[\frac{D(u+\alpha)D(u-\alpha)}{(1+T^2)^2}=1+2\beta\cos u\cos\alpha+\beta^2(\cos^2u+\cos^2\alpha-1),\qquad\frac{D(u)^2}{(1+T^2)^2}=(1+\beta\cos u)^2.\]
The second minus the first is $\beta(1-\cos\alpha)\bigl(2\cos u+\beta(1+\cos\alpha)\bigr)\ge2\beta\cos u\,(1-\cos\alpha)$. As $(1+\beta\cos u)^2\le4$ and $\log(1-y)\le-y$,
\[\log\frac{D(u+\alpha)D(u-\alpha)}{D(u)^2}\le-\frac\beta2\cos u\,(1-\cos\alpha)\le-w\cos u\,(1-\cos\alpha).\]
Here $D(u)>0$ for $|u|\le\pi/2$, since $1+\beta\cos u\ge1$. Take half of this inequality (moduli instead of squares) and sum over the zeros.
\end{proof}

We also use Laplace's method in the following form. Let $a,a'\ge c$, let $G,U$ have four bounded derivatives on $[-a',a]$, $G(0)=G'(0)=0$ and $\Re G(\zeta)\le-c\zeta^2$. Then
\begin{equation}\label{laplace}
\int_{-a'}^ae^{VG}U\,d\zeta=U(0)\Bigl(\frac{2\pi}{-VG''(0)}\Bigr)^{1/2}+O(V^{-3/2})\qquad(V\to\infty).
\end{equation}
The error term is uniform for fixed $c$ and fixed bounds for $a$, $a'$, $U$, $G$ and their derivatives.

\begin{lemma}\label{F}
Let $b<\pi/2$. There are $V,C$, depending on $b$, such that for $|\Im s|\le b$ and $v(\Re s)\ge V$
\[F(s)=e^{2K(s)}\bigl(4\pi K''(s)\bigr)^{-1/2}(1+r(s)),\qquad|r(s)|\le C/v(\Re s).\]
\end{lemma}
\begin{proof}
The function $W(\alpha)=K(s+i\alpha)+K(s-i\alpha)-2K(s)$ is even and analytic for $|\alpha|\le\alpha_0:=(\pi-b)/2$, with $W=-K''(s)\alpha^2+O(v\alpha^4)$. For real $\alpha$ with $|\alpha|\le\pi$ the quotient $f(e^{s+i\alpha})f(e^{s-i\alpha})/f(e^s)^2$, which equals $e^{W(\alpha)}$ for $|\alpha|\le\alpha_0$, has modulus at most $e^{-cv\alpha^2}$ by Lemma \ref{circle}. So the part $|\alpha|\ge\alpha_0$ of the integral is $O(e^{-cv})$, relative to $|f(e^s)|^2$. Laplace's method \eqref{laplace} on $|\alpha|\le\alpha_0$ gives $\frac1{2\pi}(\pi/K'')^{1/2}(1+O(1/v))$.
\end{proof}

\subsection{Interpolation of the squares}
Fix $p_->2$, let $\theta_*=\pi/p_-<\pi/2$, $\theta_2=(\theta_*+\pi/2)/2$ and $\theta_3=(\theta_2+\pi/2)/2$, so that $\theta_*<\theta_2<\theta_3<\pi/2$.

\begin{lemma}\label{descent}
There is $d_0>0$ such that the following holds for all $t>0$, all real $\sigma$ and $0\le\tau\le\theta_2$, with $s=\sigma+i\tau$ and $\chi(s')=\Re[k(s')-k(s)-k'(s)(s'-s)]$: we have $\chi(\sigma+iu)\le0$ for $\tau\le u\le\pi/2$, and, if $\tau=\theta_2$, then $\chi(\eta+i\pi/2)\le-cw$ for $|\eta-\sigma|\le d_0$.
\end{lemma}
\begin{proof}
We have $d\chi(\sigma+iu)/du=\phi(\tau)-\phi(u)$ with $\phi(u)=T\sin u/D(u)$, and $\phi$ increases on $[0,\pi/2]$, since $\phi'$ has the sign of $(1+T^2)\cos u+2T$. So $\chi(\sigma+iu)$ decreases on $[\tau,\pi/2]$. Let $\tau=\theta_2$. The second derivative of $\chi(\sigma+iu)$ in $u$ is $-\Re k''(\sigma+iu)\le-\cos(\theta_3)w$ for $u\le\theta_3$. Hence $\chi(\sigma+i\pi/2)\le\chi(\sigma+i\theta_3)\le-\frac12\cos\theta_3\,(\theta_3-\theta_2)^2w$. For $\eta$ near $\sigma$ the derivative of $\chi(\eta+i\pi/2)$ in $\eta$ is $\Re[k'(\eta+i\pi/2)-k'(s)]=O(w)$, as $k''=O(w)$ there.
\end{proof}

For real $\eta$ let
\[A_\eta(z)=\frac1{\pi i}\int_{\eta-i\pi/2}^{\eta+i\pi/2}F(s)e^{-2zs}\,ds.\]
This function is entire and real for real $z$, $A_\eta(k)=a_k^2$ for integers $k$ (zero for $k$ outside $\{0,\dots,n\}$), and by Cauchy's theorem, since $F$ has period $i\pi$,
\begin{equation}\label{shift}
A_{\eta'}(z)-A_\eta(z)=-\frac{2\sin\pi z}\pi\int_\eta^{\eta'}(T_2f)(-e^{2u})\,e^{-2zu}\,du.
\end{equation}

For $0<x<n$ and $|\tau|\le\theta_2$ there is exactly one real $\sigma=\sigma(\tau;x)$ with $\Re Y(\sigma+i\tau)=x$. On this curve let $y=\Im Y(s)$. Then $ds/dy=i/K''(s)$, $d\tau/dy=\Re(1/K'')>0$ and $|d\sigma/d\tau|\le\tan\theta_2$. So $s=s(y)$ with $|y|\le y_2$ and $s(-y)=\overline{s(y)}$, and the real parts of the points on the curve lie within $\theta_2\tan\theta_2$ of each other. Let $y_u(x)$ be the value of $y$ with $\tau=u$, and $y_2=y_{\theta_2}(x)$. The function $N(y):=\Re[K(s(y))-(x+iy)s(y)]$ satisfies
\begin{equation}\label{Ny}
N'(y)=\tau(y).
\end{equation}

\begin{lemma}\label{interp}
For each $D_0$ there are $V,C$ such that the following holds. If $|\sigma(0;x)|\le D_0$, $v=v(0)\ge V$, $|\eta-\sigma(\theta_2;x)|\le d_0$, $z=x+iy$ with $|\tau(y)|\le\theta_*$ and $s=s(y)$, then
\[A_\eta(z)=e^{2(K(s)-zs)}\bigl(2\pi K''(s)\bigr)^{-1}(1+e),\qquad|e|\le C/v\le1/2.\]
\end{lemma}
\begin{proof}
Let $y\ge0$; the case $y<0$ follows by conjugation. Take the following path: along the curve above for $|\tau|\le\theta_2$, then vertically from $s(\pm y_2)$ to $\Re s(y_2)\pm i\pi/2$, then horizontally to $\eta\pm i\pi/2$. On the whole path $|F(s')e^{-2zs'}|\le\exp\bigl(2\Re[K(s')-zs']\bigr)$ by Lemma \ref{circle}; let $\Delta(s')=\Re[K(s')-zs']-N(y)$.

On the curve we have $d\Delta/dy'=\Re[i(y'-y)\,ds/dy']=-(y'-y)\Re\bigl(1/K''(s(y'))\bigr)$, so $\Delta\le-c(y'-y)^2/v$.

On the upper part of the rest let $\Im s'=u\ge\theta_2$ and $\Delta_2(s')=\Re[K(s')-(x+iy_2)s']-N(y_2)$. By \eqref{Ny}, $\Delta(s')=\Delta_2(s')-\int_y^{y_2}(u-\tau(y''))\,dy''$. By Lemma \ref{descent}, summed over the zeros with base point $s(y_2)$, $\Delta_2\le0$ on the vertical piece and $\Delta_2\le-cv$ at its end; the horizontal piece is covered by Lemma \ref{descent} for the points between. The integral is at least $\int_y^{y_2}(\theta_2-\tau)\,dy''\ge cv$, since $\tau(y)\le\theta_*<\theta_2$ and $d\tau/dy\le C/v$. So $\Delta\le-cv$. On the lower part of the rest $\Delta$ is not larger, because $\Re(-zs')=-x\Re s'+y\Im s'$ and $y\ge0$.

On the curve insert Lemma \ref{F} with $b=\theta_3$. Its factor $1+r(s')$ changes the integral by at most $O(1/v)$ times the integral of the modulus. With $\zeta=(y'-y)/v$ the exponent is $2(K(s)-zs)+2vG(\zeta)$, where $G'(\zeta)=-\zeta v/K''(s')$, and \eqref{laplace} gives
\[\frac{e^{2(K-zs)}}{\pi i}\,\frac{iv}{K''}\,(4\pi K'')^{-1/2}\Bigl(\frac{\pi K''}{v^2}\Bigr)^{1/2}\bigl(1+O(1/v)\bigr)=\frac{e^{2(K-zs)}}{2\pi K''}\bigl(1+O(1/v)\bigr).\qedhere\]
\end{proof}

So for $v\ge V$ the function $A_\eta$ has no zero in this region. We take $\log A_\eta$ real on the real axis, and get
\begin{equation}\label{power}
A_\eta(z)^{p/2}=e^{p(K(s)-zs)}\bigl(2\pi K''(s)\bigr)^{-p/2}\bigl(1+O(1/v)\bigr),\qquad A_\eta(k)^{p/2}=a_k^p.
\end{equation}

\begin{lemma}\label{window}
Let $0<\theta\le\theta_*<\pi/2$. If $R_0\ge3$ and $(1+R_0)e^{-R_0}\le\cos(\theta_*)/5$, then for all $t>0$ and both signs
\[k(\pm R_0)\mp R_0\,k'(\pm R_0)\le\Re k(i\theta)-cw,\qquad w=k''(0).\]
\end{lemma}
\begin{proof}
By the substitution $t\to1/t$ it is enough to treat the sign $+$: writing $k_t$ for $k$, we have $k_t(s)=s+\log t+k_{1/t}(-s)$, and $s+\log t$ contributes $\log t$ to both sides. Let $I=k(0)-k(R_0)+R_0k'(R_0)=\int_0^{R_0}\sigma k''(\sigma)\,d\sigma$.

Let $t\ge1$ and $a=1/t$. Then $k''(\sigma)\le ae^{-\sigma}$ and $\int_0^\infty\sigma k''=\log(1+a)$, so $I\ge\log(1+a)-a(1+R_0)e^{-R_0}$, while $\Re k(i\theta)-k(0)=\frac12\log(1+a^2+2a\cos\theta)-\log(1+a)$. For $y=a^2+2a\cos\theta\in[0,3]$ we have $\log(1+y)\ge0.46\,y$. So the difference of the two sides is at most
\[\tfrac15a\cos\theta_*-0.46\,a\cos\theta\le-cw.\]

Let $t\le1$. The quotient $k''(\sigma)/w=e^\sigma(1+t)^2/(1+te^\sigma)^2$ decreases in $t$, so it is at least $4e^\sigma/(1+e^\sigma)^2$, and $I\ge4w\bigl(\log2-(1+R_0)e^{-R_0}\bigr)\ge1.9\,w$. Also $\Re k(i\theta)-k(0)=\frac12\log\bigl(1-2w(1-\cos\theta)\bigr)\ge-1.39\,w$.
\end{proof}

\subsection{The asymptotic formula}

\begin{proposition}\label{asym}
Let $2<p_-<P$. There are $V,C$ such that for $p_-\le p\le P$, every $n$, every $f\in C_n$ and every real $\lambda$ with $v=v(\lambda)\ge V$ the following holds, with $s_0=\lambda+i\theta$:
\[S(\lambda)=2\mathcal A\bigl[\cos(\pi\Psi(\lambda))+e\bigr],\qquad|e|\le C/v,\]
where
\[\mathcal A=p^{-1/2}\bigl(2\pi|K''(s_0)|\bigr)^{(1-p)/2}e^{p\Re K(s_0)},\qquad\pi\Psi(\lambda)=p\Im K(s_0)-\frac{p-1}2\arg K''(s_0),\]
and
\[S'(\lambda)=p\Re Y(s_0)\,S(\lambda)-2\mathcal Ap\,H_0\bigl[\sin(\pi\Psi(\lambda))+e'\bigr],\qquad|e'|\le C/v,\]
with $H_0=\Im Y(s_0)\ge cv$.
\end{proposition}
\begin{proof}
It suffices to take $\lambda=0$, after replacing $f(X)$ by $f(e^\lambda X)$. For complex $\omega$ with $|\omega|\le1/v$ put $\mu_0=\Re Y(i\theta)$ and $S_\omega=\sum_k(-1)^ka_k^pe^{p\omega(k-\mu_0)}$. Take $R_0$ as in Lemma \ref{window} with $R_0\ge\theta_2\tan\theta_2+2$.

\paragraph{Blocks.} Let $X_-,X_+$ be half-integers within $1$ of $Y(-R_0)$, $Y(R_0)$; since $v$ is large they lie in $(0,n)$. The function $x\mapsto\sigma(\theta_2;x)$ has derivative $1/\Re K''\le C/v$ on $[X_-,X_+]$, and the length of this interval is at most $Cv$. So there are half-integers $X_-=x_0<x_1<\dots<x_J=X_+$ with $J\le C$ such that $\sigma(\theta_2;x)$ varies by less than $d_0/2$ on each block $[x_{m-1},x_m]$. Let $\eta_m$ be its value at the middle of block $m$, let
\[B_m=\{x_{m-1}\le\Re z\le x_m,\ |\Im z|\le y_\theta(\Re z)\},\qquad F_m(z)=A_{\eta_m}(z)^{p/2}e^{p\omega(z-\mu_0)}.\]
By Lemma \ref{interp} the function $F_m$ is analytic on $B_m$, we have $F_m(k)=a_k^pe^{p\omega(k-\mu_0)}$, and $|e^{p\omega(z-\mu_0)}|\le C$ on $B_m$. By the residue theorem
\[\sum_{x_{m-1}<k<x_m}(-1)^kF_m(k)=\oint_{\partial B_m}\frac{F_m(z)}{2i\sin\pi z}\,dz.\]

\paragraph{Top.} Here $\Im z=y_\theta\ge cv$ and $1/(2i\sin\pi z)=-e^{i\pi z}(1+O(e^{-cv}))$. The top sides together form the curve $z=Y(\sigma+i\theta)$, traversed from right to left, and by \eqref{power} and $p\theta=\pi$ the integrand is, apart from a minus sign which the orientation cancels,
\[e^{\Lambda(\sigma)}(2\pi K'')^{-p/2}e^{p\omega(z-\mu_0)}\bigl(1+O(1/v)\bigr),\]
with $\Lambda(\sigma)=pK(\sigma+i\theta)-p\sigma Y(\sigma+i\theta)$. Here $\Lambda'(\sigma)=-p\sigma K''(\sigma+i\theta)$, so that on the window
\begin{equation}\label{Lam}
\Re\Lambda(\sigma)\le p\Re K(i\theta)-cv\sigma^2.
\end{equation}
The point $\sigma=0$ is inside at distance at least $1$ from the ends. With $dz=K''d\sigma$, \eqref{laplace} gives for the top
\[I=e^{pK(i\theta)}p^{-1/2}\bigl(2\pi K''(i\theta)\bigr)^{(1-p)/2}e^{ip\omega H_0}\bigl(1+O(1/v)\bigr).\]
An error factor $1+O(1/v)$ in the integrand costs $O(1/v)$ times $\int e^{\Re\Lambda}$.

\paragraph{Bottom.} The same with $-i\theta$ gives
\[\overline{e^{pK(i\theta)}\bigl(2\pi K''(i\theta)\bigr)^{(1-p)/2}}\,p^{-1/2}e^{-ip\omega H_0}\bigl(1+O(1/v)\bigr).\]

\paragraph{Cuts.} Let $\Re z=x=x_m$ with $0<m<J$, let $|y|\le y_t:=y_\theta(x)$, and let $A,A'$ be the two adjacent interpolations. By Lemma \ref{interp}, $|A|,|A'|\le e^{2N(y)}$ and $A'/A=1+O(1/v)$, so $|A^{p/2}-A'^{p/2}|\le Ce^{(p-2)N(y)}|A-A'|$. By \eqref{shift} the difference of the two integrands is at most
\[Ce^{(p-2)N(y)}\max_\eta\bigl|(T_2f)(-e^{2\eta})\bigr|e^{-2x\eta},\]
with $\eta$ between $\eta_m$ and $\eta_{m+1}$, all of them within $d_0$ of $\sigma(\theta_2;x)$. Now $(T_2f)(-e^{2\eta})=F(\eta+i\pi/2)$, so $|(T_2f)(-e^{2\eta})|\le e^{2\Re K(\eta+i\pi/2)}$ by Lemma \ref{circle}, and Lemma \ref{descent} at the base point $s(y_2)$ gives
\[\Re K(\eta+i\pi/2)-x\eta+\frac\pi2y_2\le N(y_2)-cv.\]
So the difference is at most $C\exp\bigl((p-2)N(y)+2N(y_2)-\pi y_2-2cv\bigr)$. Let $y\ge0$. The function $N$ increases and $p>2$, so $(p-2)N(y)\le(p-2)N(y_t)$. The function $2N-\pi y$ has derivative $2\tau-\pi<0$ on $[y_t,y_2]$, so $2N(y_2)-\pi y_2\le2N(y_t)-\pi y_t$. In total the exponent is at most
\[pN(y_t)-\pi y_t-2cv=\Re\Lambda(\sigma(\theta;x))-2cv\le p\Re K(i\theta)-2cv\]
by \eqref{Lam}. So the cuts contribute at most $Cve^{-cv}e^{p\Re K(i\theta)}$. For $y<0$ use symmetry.

\paragraph{Ends.} On $\Re z=X_\pm$ the integrand is at most $C\exp(pN(y)-\pi|y|)$. The derivative of this exponent is $p\tau-\pi\le0$ for $0\le y\le y_t$. At $y=0$ the exponent is $p(K(\sigma')-\sigma'Y(\sigma'))$ with $\sigma'=\pm R_0+O(1/v)$, which is at most $p\Re K(i\theta)-cv$ by Lemma \ref{window}, summed over the zeros.

\paragraph{Tails.} For $k>X_+$ we have $a_k\le e^{K(R_0)-R_0k}$, so
\[\sum_{k>X_+}a_k^p\bigl|e^{p\omega(k-\mu_0)}\bigr|\le Ce^{p(K(R_0)-R_0Y(R_0))}\le Ce^{p\Re K(i\theta)-cv},\]
and similarly for $k<X_-$.

\paragraph{Conclusion.} Together, with $g_0=\pi\Psi(0)$,
\[S_\omega=\mathcal A\bigl[e^{i(g_0+p\omega H_0)}+e^{-i(g_0+p\omega H_0)}+O(1/v)\bigr]\qquad(|\omega|\le1/v).\]
For $\omega=0$ this is the first formula. Cauchy's estimate on $|\omega|\le1/v$ gives $S_\omega'(0)=-2\mathcal ApH_0\sin g_0+\mathcal A\cdot O(1)$, where $H_0\ge cv$, and $S'_\omega(0)=S'(0)-p\mu_0S(0)$.
\end{proof}

\section{The compact family and the integers}

\begin{lemma}\label{local}
Let $p>0$. Suppose that no $f\in C_n$ and real $\lambda$ satisfy $S(\lambda)=S'(\lambda)=0$. Then $T_pf$ has $n$ simple real zeros for every $f\in C_n$.
\end{lemma}
\begin{proof}
For $t_i=L^i$ with $L$ large the zeros of $T_pf$ are real and simple, by Lemma \ref{sign}. The set $(0,\infty)^n$ of parameters $(t_1,\dots,t_n)$ is connected, and the set of parameters for which there are $n$ simple real zeros is open. At a boundary point of this set in $(0,\infty)^n$ all zeros are real and negative, as limits, and one of them is multiple.
\end{proof}
So the points where the sign is tested need not be ordered globally: only one radius at a time matters.

\begin{proposition}\label{simple}
For each $\varepsilon>0$ there is $V=V(\varepsilon)$ such that for all $p\ge2+\varepsilon$, all $n$ and all $f\in C_n$ every real zero $-e^{p\lambda}$ of $T_pf$ with $v(\lambda)\ge V$ is simple.
\end{proposition}
\begin{proof}
For $p\ge p_0$ use Theorem \ref{T1}. Otherwise apply Proposition \ref{asym} with $p_-=2+\varepsilon$ and $P=p_0$; we may assume $p_0>p_-$. The equations $S=S'=0$ give $|\cos\pi\Psi|\le C/v$ and $|\sin\pi\Psi|\le C/v$, which is impossible for large $v$.
\end{proof}

Recall the families $\mathcal G_V$ and $Q_V$ of Section 1. We have $|g(X)|\le e^{4V|X|}$ for $g\in\mathcal G_V$, so $Q_V$ is compact for locally uniform convergence on $\mathbb C\setminus\{0\}$, and $b_k\le C_R R^{-|k|}$ for every $R>0$. The coefficients of $g,h\in\mathcal G_V$ are at most $(4V)^k/k!$, and the convolution gives
\begin{equation}\label{coef}
b_k\le\sum_{i\ge0}\frac{(4V)^{|k|+2i}}{(|k|+i)!\,i!}\le e^{16V^2}\,\frac{(4V)^{|k|}}{|k|!}.
\end{equation}
If $f\in C_n$ has $v(0)\le V$, then $f=\mathrm{const}\cdot X^m\Phi$ with $\Phi\in Q_V$. Indeed, put the factors with $t_i\le1$ into $g$, write the others as $t_iX(1+X^{-1}/t_i)$ and put $1+X/t_i$ into $h$, and use $w\ge t/4$ for $t\le1$, where $w=t/(1+t)^2$ is the contribution of the zero to $v(0)$. Let
\[D_p(\Phi)=\Bigl|\sum_k(-1)^kb_k^p\Bigr|+\Bigl|\sum_k(-1)^kk\,b_k^p\Bigr|.\]
This is continuous in $(p,\Phi)$ on $(0,\infty)\times Q_V$, and $D_p(\Phi)=0$ means that $\sum b_k^pX^k$ has a multiple zero at $X=-1$.

\begin{proof}[Proof of Theorem \ref{T6}]
Let $V=V(\varepsilon)$ be as in Proposition \ref{simple}, so that $D_p>0$ on $Q_V$ by assumption. Let $f\in C_n$ and suppose that $S(\lambda)=S'(\lambda)=0$. By Proposition \ref{simple}, $v(\lambda)<V$. Replacing $f(X)$ by $f(e^\lambda X)$ we may take $\lambda=0$ and write $f=\mathrm{const}\cdot X^m\Phi$. The pair $(S,S')$ vanishes at $0$ if and only if $D_p(\Phi)=0$, since the factor $X^m$ only changes a sign and adds a multiple of the first sum to the second. This is a contradiction, and Lemma \ref{local} applies.
\end{proof}

\begin{corollary}\label{open}
Under the assumption of Theorem \ref{T6} the same conclusion holds for all $p'\ge2+\varepsilon$ near $p$.
\end{corollary}
\begin{proof}
By compactness and continuity $D_{p'}>0$ on $Q_V$, and $V$ is the same for all $p'\ge2+\varepsilon$.
\end{proof}
Moreover, if $D_p>0$ on $Q_{V(\varepsilon)}$ for all $p\in[2+\varepsilon,3+\varepsilon]$, then $E$ contains $[2+\varepsilon,3+\varepsilon]$; since $1\in E$ and $E$ is closed under addition, it contains $[2+\varepsilon,\infty)$.

\begin{lemma}\label{integer}
Let $q\ge3$ be real with $q-1\in E$, and let $\Phi\in Q_V$. Then $\sum b_k^qX^k$ has no multiple zero on the negative axis. In particular $D_q>0$ on $Q_V$.
\end{lemma}
\begin{proof}
Suppose that $\sum b_k^qX^k$ has a multiple zero on the negative axis. We rescale $X$ in $\Phi$ and divide by a constant factor and a power of $X$. This gives a member of some $Q_{V'}$, and the zero is at $-1$. So let $-1$ be a zero of multiplicity at least $2$ of $A(X)=\sum b_k^qX^k$. Let $c_k=b_k^{q-1}$ and $B_j=\sum_k(-1)^kc_kb_{k-j}$, so that $B_0=A(-1)=0$. The function $\Phi$ is a locally uniform limit of $\mathrm{const}\cdot X^{-m}f_l$ with polynomials $f_l$ having positive coefficients and only real zeros, and $c_k$ is the limit of the coefficients of $\mathrm{const}\cdot X^{-m}T_{q-1}f_l$, which has only real zeros since $q-1\in E$.

We use the following fact of Szeg\H o, Malo and Schur \cite{rs}. Let $g$ have nonnegative coefficients and only zeros in $(-\infty,0]$, and let all zeros of the polynomial $u$ lie in a closed half-plane $\mathcal K$ with $0$ on its boundary. Then the Hadamard product of $u$ and $g$ is identically zero, or the same holds for its zeros. Indeed, let $N=\deg u$. Replacing $g$ by $g\cdot(1+\epsilon X)^N$ with $\epsilon\to0$, we may assume $\deg g\ge N$. If $g_0=\dots=g_N=0$, then the product is zero. Otherwise $g_N>0$, so the polynomial $G=\sum_{k\le N}\binom Nkg_kX^k$ has degree $N$, and it has only zeros in $(-\infty,0]$ by the theorem of Malo and Schur, and by the composition theorem of Szeg\H o the zeros of the Hadamard product have the form $-\kappa\beta$ with $\kappa\in\mathcal K$ and $\beta$ a zero of $G$. Applying this to the two half-planes bounded by the real axis gives the version for real zeros.

(i) \emph{We have $B_1=B_{-1}=0$.} For real $\epsilon$ of either sign $(1+\epsilon X)f_l$ has only real zeros. So $A+\epsilon A_1$, with $A_1=\sum c_kb_{k-1}X^k$, has only real zeros. If $B_1=A_1(-1)\ne0$, then near $-1$ the equation $A=-\epsilon A_1$ has non-real solutions for one sign of $\epsilon$, because the zero of $A$ has multiplicity at least $2$. The same argument with $1+\epsilon/X$ gives $B_{-1}=0$.

(ii) \emph{For integers $m,M\ge0$ the polynomial $R(z)=\sum_{j=0}^m\binom mjB_{j-M}z^j$ is zero or has only real zeros.} For $\Im z>0$ the zeros of $u=(1+zX)^mf_l$ lie in the closed upper half-plane. Let $n_l=\deg f_l\ge1$. If $M>m+n_l$, the Hadamard product of $u$ and $X^MT_{q-1}f_l$ is zero for every $z$, and there is nothing to show for this $l$. If $M\le m+n_l$, it is not identically zero in $X$ for any $z$ with $\Im z>0$. For $M=0$ this follows from $u_0>0$, and for $M\ge m$ from the top coefficient of $u$, where $u_k$ denotes the coefficients of $u$. For $1\le M<m$ the product could only vanish if $u_M=\dots=u_{M+n_l}=0$. As $u_0\ne0$ and $n_l\ge1$, there would be an index $k$ with $1\le k\le M$, $u_{k-1}\ne0$ and $u_k=u_{k+1}=0$. The derivative $u^{(k-1)}$ is not constant, and by the Gauss-Lucas theorem its zeros $x_i$ lie in the closed upper half-plane. The numbers $s_i=1/x_i$ satisfy $\Im s_i\le0$, $\sum s_i=0$ and $\sum s_i^2=0$. So all $s_i$ are real, and then all are $0$, which is impossible. Hence the product does not vanish for $\Im X<0$. Let $X\to-1$ from there. By Hurwitz's theorem in $z$, the value at $X=-1$ is identically zero or has no zeros in $\Im z>0$. Pass to the limit in $l$, again by Hurwitz's theorem. Since $R$ has real coefficients, the claim follows.

(iii) A polynomial with only real zeros has no two consecutive zero coefficients between nonzero ones. By (i), and by (ii) with $m$ and $M$ large, we get $B_j=0$ for all $j\ge-1$, or $B_j=0$ for all $j\le1$.

(iv) Let $I$ be the support of $(b_k)$, an interval, which is also the support of $(c_k)$. Since $A(-1)=0$, the set $I$ is not a single point. Let $\Theta(X)=\sum c_kX^k$. On $\mathbb C\setminus\{0\}$ we have
\[\Theta(-1/z)\,\Phi(z)=\sum_jB_jz^{-j}.\]
This is not identically zero, as $\Phi$ and $\Theta$ are not. By (iii) it has only exponents at most $-2$, or only exponents at least $2$. If $I=[i_0,i_1]$ is finite, the extreme exponents of the left side are $\pm(i_1-i_0)$, with nonzero coefficients, which is a contradiction. So let $i_1=\infty$; the case $i_0=-\infty$ is symmetric under $X\to1/X$.

Now $\Theta(X)=\mathrm{const}\cdot X^{m'}g_1(X)h_1(1/X)$ with $g_1,h_1$ of the form $e^{\beta X}\prod(1+\tau_iX)$, where $\beta,\tau_i\ge0$ and $\beta+\sum\tau_i<\infty$. Indeed, $\Theta$ is a nonzero limit of the functions $\mathrm{const}\cdot X^{-m}T_{q-1}f_l$; their means and variances at radius $1$ converge, so the variances are bounded. All coefficients are nonnegative, so $c_{m'+k}\ge\mathrm{const}\cdot(g_1)_k$ and $c_{m'-k}\ge\mathrm{const}\cdot(h_1)_k$ with a positive constant, where $(g_1)_k$ denotes a coefficient of $g_1$. For large $|k|$ we have $c_k=b_k^{q-1}\le\bigl(C^{|k|}/|k|!\bigr)^2$ by \eqref{coef}, since $q-1\ge2$. So $g_1$ and $h_1$ have order at most $1/2$. Write $\Phi(X)=g(X)h(1/X)$.

\emph{Exponents bounded above.} Near $z=\infty$ we have $\Theta(-1/z)\Phi(z)=\mathrm{const}\cdot z^{-m'}g(z)h_1(-z)\,(1+O(1/z))$. So the entire function $g(z)h_1(-z)$ is a polynomial. Here $g$ is not a polynomial, since $i_1=\infty$. Its zeros are negative and those of $h_1(-z)$ are positive, so none cancel. Hence both have finitely many zeros, $g(z)$ is $e^{\alpha z}$ times a polynomial with $\alpha>0$, and $h_1(-z)$ is $e^{-\alpha z}$ times a polynomial, against order at most $1/2$.

\emph{Exponents bounded below.} With $Z=1/z\to\infty$ we have $\Theta(-Z)\Phi(1/Z)=\mathrm{const}\cdot Z^{m'}g_1(-Z)h(Z)\,(1+O(1/Z))$, so $g_1(-Z)h(Z)$ is a polynomial. The sequence $(c_k)$ has infinite support to the right, so $g_1$ is not a polynomial. As before $g_1(Z)$ is $e^{\alpha Z}$ times a polynomial with $\alpha>0$, against order at most $1/2$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{T5}]
Lemma \ref{integer} gives $D_q>0$ on $Q_V$ for every $V$. Apply Theorem \ref{T6} and Corollary \ref{open} with $\varepsilon=1/2$. The integers are in $E$ by Proposition \ref{P2}, so every integer $q\ge3$ satisfies the hypothesis.

In the last statement one direction is clear. Conversely, let $E$ contain all $p$ with $2<p<3-\delta(3)$. Since $[3-\delta(3),3]\subset E$ and $E$ is closed, $E$ contains $[2,3]$, hence $[2,\infty)$ by Proposition \ref{P2}.
\end{proof}

\section{Scope}

The constant $p_0$ of Theorem \ref{T1} is effective, but the constants in the proof give only a very large number. The numbers $\delta(q)$ and $V(\varepsilon)$ are not computed, and $\delta(q)$ comes from a compactness argument. Theorem \ref{T6} gives no $V$ that works for all $p>2$ at once. The proof of Theorem \ref{T4} uses computer algebra: the program \texttt{sim/cert.py} expands the polynomials of Lemma \ref{cert} with exact integer coefficients and checks that none is negative, and \texttt{sim/base.py} uses ball arithmetic to check Lemma \ref{base}. Both need the library python-flint and are at \url{https://github.com/ssenge/LAIF/tree/main/laif/coefficient-powers-all-degrees}.

\section*{Use of AI}
The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content.


\begin{thebibliography}{9}
\bibitem{kim} M. Kim. Real zeros of coefficientwise powers of quintics. Hexagon preprint 2612.01448v1, 2026.
\bibitem{khare} A. Khare. Matrix Analysis and Entrywise Positivity Preservers. Lecture notes.
\bibitem{quintic} S. Senge. Sharp exponents for coefficientwise powers of real-rooted polynomials of degree five and six. 2026. \url{https://github.com/ssenge/LAIF/tree/main/laif/quintic-coefficient-powers}.
\bibitem{quartic} Anonymous. The sharp exponent for ordinary Hadamard powers of quartics with positive coefficients. Preprint, 2026. \href{https://doi.org/10.5281/zenodo.22346503}{doi:10.5281/zenodo.22346503}.
\bibitem{km} Z. Kabluchko and A. Marynych. Real-rootedness of $\sum_{k=0}^n\binom nk^\gamma z^k$ and $\sum_{k=0}^\infty z^k/(k!)^\gamma$. arXiv:2611.40129, 2026.
\bibitem{rs} Q. I. Rahman and G. Schmeisser. Analytic Theory of Polynomials. London Mathematical Society Monographs, New Series 26, Oxford University Press, 2002.
\bibitem{wz} Y. Wang and B. Zhang. Hadamard powers of polynomials with only real zeros. Linear Algebra and its Applications 439 (2013), 3173--3176.
\end{thebibliography}
\end{document}